\documentclass[12pt,reqno]{amsart}
\usepackage{pifont}
\usepackage{mathrsfs}
\usepackage{geometry}
\usepackage{titletoc}
\usepackage{stix2}

\usepackage{amsmath}
\usepackage{amssymb} 
\usepackage{enumitem} 
\usepackage{mathtools} 
\usepackage[table]{xcolor} 
\usepackage[all]{xy} 
\usepackage{tikz} 
\usepackage{tikz-cd}
\usepackage{indentfirst} 
\usepackage[nil,english]{babel} 
\usepackage{setspace} 
\usepackage{microtype}

\usepackage[colorlinks,linkcolor=red,anchorcolor=green,citecolor=blue]{hyperref} 
\hypersetup{linktocpage = true} 

\usepackage{rotating} 

\usepackage{ytableau} 
\usepackage{longtable} 
\newcolumntype{M}[1]{>{\centering\arraybackslash}m{#1}} 

\usepackage{fancyhdr}

\newcommand{\id}{{\rm id}}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{notation}[thm]{Notation}

\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}

\newcommand{\btheorem}{\begin{thm}}
    \newcommand{\etheorem}{\end{thm}}
\newcommand{\bproposition}{\begin{prop}}
    \newcommand{\eproposition}{\end{prop}}
\newcommand{\bdefinition}{\begin{defn}}
    \newcommand{\edefinition}{\end{defn}}
\newcommand{\bcorollary}{\begin{cor}}
    \newcommand{\ecorollary}{\end{cor}}
\newcommand{\bproof}{\begin{proof}}
    \newcommand{\eproof}{\end{proof}}
\newcommand{\bremark}{\begin{remark}}
    \newcommand{\eremark}{\end{remark}}
\newcommand{\eexample}{\end{example}}
\newcommand{\bexample}{\begin{example}}

\newcommand{\elemma}{\end{lemma}}
\newcommand{\blemma}{\begin{lemma}}

\newcommand{\bnotation}{\begin{notation}}
	\newcommand{\enotation}{\end{notation}}

\renewcommand{\phi}{\varphi}

\newcommand{\beq}{\begin{equation}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\ee}{\end{eqnarray*}}
\newcommand{\be}{\begin{eqnarray*}}

\newcommand{\bd}{\begin{enumerate}}
    \newcommand{\ed}{\end{enumerate}}

\newcommand{\C}{{\mathbb C}}

\newcommand{\R}{{\mathbb R}}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\numberwithin{equation}{section} 

\makeatletter

\usepackage{fancyhdr}
\renewcommand{\leq}{\leqslant}

\renewcommand{\geq}{\geqslant}

\newcommand{\kh}{\hspace*{\fill}}

\title{Complete K\"{a}hler manifolds with nonnegative
holomorphic~bisectional curvature are Oka}

\author{Anrui Wang}

\address{Anrui Wang, Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{war25@mails.tsinghua.edu.cn}

\begin{document}

\begin{abstract}
We prove that every complete K\"ahler manifold with nonnegative
holomorphic bisectional curvature is Oka. The proof rests on the
complex homogeneity of the universal cover and the invariance of
the Oka property under holomorphic coverings. It follows that a
complex manifold $N$ is Brody hyperbolic if and only if every
holomorphic map from any such K\"ahler manifold to $N$ is constant.
\end{abstract}

\maketitle
    \setcounter{tocdepth}{2}

\raggedbottom
\section{Introduction}

We assume that all manifolds are connected unless otherwise stated.
We write HBSC for holomorphic bisectional curvature, with the sign
convention that the Fubini--Study metric has positive HBSC.
We consider all pairs of complex lines in each tangent space.
When the two lines coincide, HBSC equals the holomorphic sectional
curvature. Our main result is the following.

\btheorem\label{F}
Let $(M,\omega)$ be a complete K\"ahler manifold with nonnegative
holomorphic bisectional curvature. Then $M$ is Oka.
\etheorem

The key observation is that the universal cover is complex homogeneous.
In the compact case this follows from Mok's uniformization
theorem~\cite{Mok88}. In the noncompact case we use the author's
splitting theorem~\cite[Theorem~1.5]{WangHBSC}, whose proof relies on
the uniformization theorem for strictly positive
HBSC~\cite[Theorem~1.1]{OpenAI26}. In both cases, Grauert's theorem
shows that the universal cover is Oka. The Oka property then descends
to the manifold itself. We impose no upper bound on the
curvature and no condition on volume growth.

In the compact case, An, Du, Guo, Wang and
Xie~\cite[Corollary~8.6]{AnEtAl26} proved that nonnegative
holomorphic sectional curvature suffices for the Oka property.

\subsection{Oka manifolds and entire curves}

\kh\par\nopagebreak
We recall the definition of an Oka manifold
\cite[Definitions~2.1 and~2.3]{Forstneric13}.

\bdefinition\label{def:oka}
A complex manifold $X$ is \textbf{Oka} if it has the
\textbf{convex approximation property}. That is, for every integer
$m\geq1$, every nonempty compact convex set $L\subset\C^m$ and every
holomorphic map $f\colon U\to X$ defined on an open neighborhood $U$
of $L$, there are entire maps $f_j\colon\C^m\to X$ such that
\[
    \sup_{z\in L}d_X(f_j(z),f(z))\longrightarrow0
    \qquad\text{as }j\to\infty,
\]
where $d_X$ is any distance inducing the topology of $X$.
\edefinition

\filbreak
Forstneri\v{c}~\cite[Corollary~1.3, (a) and~(c)]{Forstneric05}
proved that $X$ is Oka if and only if it has the
\textbf{basic Oka property with interpolation}. This means that for
every Stein manifold $S$ and every closed complex subvariety $A\subseteq S$,
any continuous map $f\colon S\to X$ with $f|_A$ holomorphic can be
deformed to a holomorphic map by a homotopy fixed on~$A$.
Here $A$ carries its reduced structure and need not be connected.

An \textbf{entire curve} in $X$ is a holomorphic map $\C\to X$.
We call $X$ \textbf{strongly $\C$-connected} if any two of its points
lie in the image of a single entire curve. A complex manifold $N$ is
\textbf{Brody hyperbolic} if every entire curve in $N$ is constant.

\bproposition\label{prop:entire}
Let $X$ be an Oka manifold.

(1) For any $p,q\in X$ there is a holomorphic map $F\colon\C\to X$
with $F(0)=p$ and $F(1)=q$. In particular, $X$ is strongly
$\C$-connected.

(2) Every holomorphic map from $X$ to a Brody hyperbolic manifold is
constant.
\eproposition

\bproof
(1) Since $X$ is connected and locally path connected, there is a path
$c\colon[0,1]\to X$ from $p$ to $q$. Choose a continuous function
$\chi\colon\R\to[0,1]$ with $\chi(t)=0$ for $t\leq1/3$ and
$\chi(t)=1$ for $t\geq2/3$. The map
\[
    u\colon\C\longrightarrow X,\qquad u(z)=c(\chi(\operatorname{Re}z)),
\]
is continuous and equals $p$ near $0$ and $q$ near $1$. Thus $u$
is holomorphic near the closed complex subvariety $A=\{0,1\}$ of $\C$.
Since $\C$ is Stein, interpolation gives an entire curve
$F\colon\C\to X$ with $F|_A=u|_A$.

(2) Let $f\colon X\to N$ be holomorphic, where $N$ is Brody hyperbolic.
For any $p,q\in X$, choose $F$ as in~(1). The entire curve $f\circ F$
is constant, so $f(p)=f(q)$.
\eproof

\subsection{A Liouville property}

\kh\par\nopagebreak
Theorem~\ref{F} yields a characterization of Brody hyperbolicity.

\bcorollary\label{cor:brody}
Let $N$ be a complex manifold. The following statements are equivalent.

(1) $N$ is Brody hyperbolic.

(2) For every complete K\"ahler manifold $M$ with nonnegative HBSC,
every holomorphic map $M\to N$ is constant.

(3) For every complete noncompact K\"ahler manifold $M$ with
nonnegative HBSC, every holomorphic map $M\to N$ is constant.
\ecorollary

\bproof
Theorem~\ref{F} and Proposition~\ref{prop:entire}(2) give
$(1)\Rightarrow(2)$, and $(2)\Rightarrow(3)$ is immediate.
For $(3)\Rightarrow(1)$, take $M=\C$ with its complete flat
K\"ahler metric.
\eproof

For comparison, suppose that $M$ is a complete K\"ahler manifold with
nonnegative Ricci curvature and that $N$ is K\"ahler.
By Yau's Schwarz lemma~\cite{Yau78}, every holomorphic map $M\to N$
is constant if the HBSC of $N$ is bounded above by a negative constant.
Royden~\cite[Corollary~1, p.~554]{Royden80} showed that it suffices to
impose this bound on the holomorphic sectional curvature of $N$.
Taking $M=\C$ shows that either bound implies Brody hyperbolicity.
Corollary~\ref{cor:brody} assumes nonnegative HBSC on the source
and requires no metric on the target.

\section{Preliminaries and proof of the main theorem}

\subsection{Complex homogeneous manifolds and holomorphic coverings}

\kh\par\nopagebreak
A complex manifold $X$ is \textbf{complex homogeneous} if some complex
Lie group acts transitively and holomorphically on $X$. We use
Grauert's theorem~\cite{Grauert57} in the formulation of
Forstneri\v{c}~\cite[Theorem~2.6]{Forstneric13}.

\btheorem[Grauert]\label{thm:grauert}
Every complex Lie group and, more generally, every complex
homogeneous manifold is an Oka manifold.
\etheorem

A \textbf{holomorphic covering} is a surjective covering map that is
locally biholomorphic. For completeness, we give a proof of the
following result~\cite[Proposition~2.8]{Forstneric13}.

\bproposition\label{prop:cover}
Let $\pi\colon\widetilde X\to X$ be a holomorphic covering map.
Then $X$ is Oka if and only if $\widetilde X$ is Oka.
\eproposition

\bproof
(1) Suppose that $\widetilde X$ is Oka. Let $m,L,U$ and $f$ be as in
Definition~\ref{def:oka}. Since $L$ is compact, we can choose $\delta>0$
so that the open $\delta$-neighborhood $V$ of $L$ lies in $U$.
As the sum of $L$ and an open Euclidean ball, $V$ is convex and hence
simply connected. Fix $z_0\in L$. Choosing a point over $f(z_0)$
determines a unique lift $\widetilde f\colon V\to\widetilde X$ of $f|_V$.
This lift is holomorphic because $\pi$ is locally biholomorphic.

By convex approximation, there are entire maps
$\widetilde f_j\colon\C^m\to\widetilde X$ converging uniformly to
$\widetilde f$ on $L$. Choose a compact neighborhood $Q$ of
$\widetilde f(L)$ in $\widetilde X$. Since $\widetilde f(L)$ is compact
and lies in the interior of $Q$, we have $\widetilde f_j(L)\subseteq Q$
for all sufficiently large $j$. The uniform continuity of $\pi|_Q$
then gives $\pi\circ\widetilde f_j\to f$ uniformly on $L$.
Thus $X$ is Oka.

(2) Conversely, suppose that $X$ is Oka. Let $S$ be a Stein manifold,
$A\subseteq S$ a closed complex subvariety and $u\colon S\to\widetilde X$
a continuous map whose restriction to $A$ is holomorphic.
Applying interpolation to $\pi\circ u$, we obtain a homotopy
$v_t\colon S\to X$, $0\leq t\leq1$, fixed on $A$, with $v_0=\pi\circ u$
and $v_1$ holomorphic. By the homotopy lifting property of coverings,
$v_t$ lifts to a homotopy $\widetilde v_t$ with $\widetilde v_0=u$.
For each $a\in A$, the path $t\mapsto v_t(a)$ is constant, so uniqueness
of path lifting gives $\widetilde v_t(a)=u(a)$ for all $t$.
Since $\pi\circ\widetilde v_1=v_1$ and $\pi$ is locally biholomorphic,
$\widetilde v_1$ is holomorphic. This proves the basic Oka property
with interpolation for $\widetilde X$, so $\widetilde X$ is Oka.
\eproof

\subsection{The universal cover and the Oka property}

\kh\par\nopagebreak
\bproof[Proof of Theorem~\ref{F}]
Let $(M,\omega)$ be a complete K\"ahler manifold with nonnegative HBSC.
The result is immediate if $M$ is a point. Otherwise, let
$\pi\colon\widetilde M\to M$ be the universal covering. On each sheet over
an evenly covered coordinate neighborhood in $M$, we use the pullback
of its holomorphic chart. These charts make $\pi$ locally biholomorphic.

\textbf{Step 1. The biholomorphic splitting of the universal cover.}\par\nopagebreak
We first show that there is a biholomorphism
\begin{equation}\label{eq:splitting}
    \widetilde M\simeq K\times\C^\ell,
    \qquad \ell=\dim_{\C}M-\dim_{\C}K\geq0,
\end{equation}
where $K$ is either a point or a simply connected compact complex
manifold admitting a Hermitian symmetric metric. We regard $\C^0$ as a point.

\filbreak
(1) If $M$ is compact, Mok's theorem~\cite[Main Theorem]{Mok88} gives
\[
   \widetilde M\simeq \C^\ell\times
   \prod_{i=1}^{a}\mathbb P^{n_i}\times\prod_{j=1}^{b} H_j,
\]
where each $H_j$ is an irreducible Hermitian symmetric space of compact
type. Let $K$ be the product of the compact factors, or a point if
$a=b=0$. Since $\widetilde M$ retracts onto $\{0\}\times K$, the factor
$K$ is simply connected. The Fubini--Study metrics on the projective
spaces $\mathbb P^{n_i}$ and the symmetric metrics on the $H_j$ together
give a Hermitian symmetric metric on $K$.

(2) If $M$ is noncompact, so is $\widetilde M$ since $\pi$ is continuous
and surjective. The pullback form $\pi^*\omega$ makes $\pi$ a local
holomorphic isometry, so $\widetilde M$ has nonnegative HBSC.

To check completeness, let $\widetilde c$ be a geodesic in $\widetilde M$
defined near $0$. Since $M$ is complete, $\pi\circ\widetilde c$ extends
to a geodesic on $\R$. Lift this extension through $\widetilde c(0)$ at
time $0$. The lift is a geodesic because $\pi$ is a local isometry,
and it extends $\widetilde c$ by uniqueness of path lifting.
Thus $(\widetilde M,\pi^*\omega)$ is complete by Hopf--Rinow.
Since $\widetilde M$ is also simply connected, the splitting
theorem~\cite[Theorem~1.5]{WangHBSC} gives~\eqref{eq:splitting}
with $\ell\geq1$.

\textbf{Step 2. Complex homogeneity of the universal cover.}\par\nopagebreak
(3) We construct a transitive holomorphic action of a connected complex
Lie group $G$ on $K$. If $K$ is a point, we take $G$ to be the trivial
group. Otherwise, choose a Hermitian symmetric metric on $K$.
This metric may differ from the one induced by the splitting.

Since $K$ is compact, any $x,y\in K$ can be joined by a geodesic
$c\colon[0,1]\to K$. The symmetry $s$ at the midpoint $c(1/2)$ is a
global holomorphic isometry that fixes $c(1/2)$ and has differential
$-\id$ there. Thus the geodesics $s\circ c$ and $t\mapsto c(1-t)$
have the same position and velocity at $t=1/2$. They coincide by
uniqueness, so $s(x)=y$.

Thus the biholomorphism group $\operatorname{Aut}(K)$ acts transitively.
Since $K$ is compact, the Bochner--Montgomery theorem~\cite{BM47}
implies that $\operatorname{Aut}(K)$ is a complex Lie group acting
holomorphically on $K$. This group may be disconnected. Its orbit maps
are submersions by transitivity and hence are open. The identity
component $G=\operatorname{Aut}(K)^0$ is open, so every $G$-orbit is
open in $K$. Since $K$ is connected, $G$ acts transitively.

(4) Combining this action with translations on $\C^\ell$, we obtain
a transitive holomorphic action of $G\times(\C^\ell,+)$ on $K\times\C^\ell$
given by
\[
    ((g,v),(x,z))\longmapsto (g\cdot x,z+v).
\]
By~\eqref{eq:splitting}, $\widetilde M$ is complex homogeneous.

\textbf{Step 3. Descent to $M$.}\par\nopagebreak
By Theorem~\ref{thm:grauert}, $\widetilde M$ is Oka. Proposition~\ref{prop:cover}
applied to $\pi$ now shows that $M$ is Oka.
\eproof

\bremark
Let $(M,\omega)$ be as in Theorem~\ref{F}. Suppose in addition that
$M$ is noncompact and that its Ricci curvature is positive definite
at some point. Since nonnegative HBSC implies nonnegative
Ricci curvature by contraction, the Ricci curvature is quasi-positive.
By~\cite[Theorem~1.1(1)]{WangRicci}, $M$ is simply connected. The
universal covering $\pi$ is therefore a biholomorphism, so Step~2
shows that $M$ itself is complex homogeneous.
\eremark

\newpage

\noindent\textbf{Declaration of AI use.} The author used ChatGPT 6.3 to assist in preparing this note.

\end{document}